\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.08in,top=1.02in,bottom=1.06in,headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={A bounded degree ratio for minimally 1-tough graphs of large minimum degree},pdfauthor={Joshua Wicoff},pdfsubject={An affirmative answer to Ma and Yang}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}

\newcommand{\refitem}[1]{\par\hangindent=1.8em\hangafter=1\makebox[1.8em][l]{[#1]}\ignorespaces}
\begin{document}\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink}A bounded degree ratio for minimally\\[3pt]1-tough graphs of large minimum degree\par}
\vspace{3pt}{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small\lead{Abstract}For each integer \(s\ge2\) we construct a minimally \(1\)-tough graph with minimum degree at least \(s\) and maximum degree at most \(4\cdot10^9s\). This answers a question of Ma and Yang. We assign overlapping intervals of path labels to control the degrees of the endpoints. On the interiors, a cyclic arrangement gives each vertex \(s\) incident edges with individual witnesses to their necessity. The same arrangement bounds the number of contacts at each vertex of the separating clique.\par\endgroup

\sect{1}{The question and the construction}
Write \(\omega(H)\) for the number of components of a finite simple graph \(H\). Its toughness \(\tau(H)\) is the minimum of \(|S|/\omega(H-S)\) over vertex sets \(S\) leaving at least two components, with minimum \(+\infty\) for an empty family. A graph is \(1\)-tough if \(\tau(H)\ge1\), and minimally \(1\)-tough if \(\tau(H)=1\) and deleting any edge lowers the toughness.

Luo and Wu [1] constructed minimally \(1\)-tough graphs of minimum degree three. Ma and Yang [2] obtained arbitrarily large minimum degree and asked on p.~9 whether the maximum degree could simultaneously be bounded by an absolute constant times the minimum degree. For comparison, Russell [3] gives a family of order \(10m-3\) and minimum degree at least \(m-3\) at toughness four. Here we answer the question at toughness one.

\lead{Theorem}For every integer \(s\ge2\) there exists a minimally \(1\)-tough graph \(G\) with
\[
 s\le\delta(G)\le\Delta(G)\le 4\cdot10^9s .
\]
In particular one constant works for all \(s\). We make no attempt to minimize it.

We use the clique and paths of [2], including their cut criterion and the method of forcing edges before taking a minimal spanning subgraph. The difficulty is that each path needs many contacts with the clique, yet the removal of a single contact must matter if it is to be forced. We use two kinds of witnesses. An endpoint contact is tested by a set that activates exactly the other labels of a window together with two special paths. An interior contact is tested by just two clique vertices that appear together at consecutive positions exactly once.

\sect{2}{A cut test}
The host \(F\) consists of a clique \(T\), precisely \(|T|\ge2\) disjoint paths outside \(T\), each of order at least two, and edges called \emph{contacts} from the clique to path vertices. Every path vertex will have a contact. For \(\varnothing\ne U\subsetneq T\), a path is \emph{active} if an endpoint has a neighbor in \(U\) or two consecutive vertices each have a neighbor in \(U\). Write \(a(U)\) for the number of active paths.

By [2, Lemma 2], building on the component counts of [1],
\[
 \max_{S:\,T\setminus S=U}\bigl(\omega(F-S)-|S|\bigr)=1+|U|-a(U).
 \tag{1}
\]
Indeed, the surviving clique lies in one component. After \(r\) deletions on a path there are at most \(r+1\) components there outside the clique component. Equality requires the deleted positions to be mutually nonconsecutive and internal and to include every position meeting \(U\). An active path therefore contributes at most \(r\). Summing gives the upper bound. Attain it by deleting \(T\setminus U\) and, on the inactive paths only, all positions meeting \(U\). This proof of (1) works also after deletion of any one contact.

If all of \(T\) is deleted, the remaining paths contribute at most \(|S|\) components. If all of \(T\) survives, every remaining vertex is connected to it. Thus we need only show
\[
 a(U)\ge |U|+1 \qquad(\varnothing\ne U\subsetneq T). \tag{2}
\]
Deleting \(T\) itself then certifies toughness exactly one. After a contact deletion, \(a(U)\le |U|\) for even one such \(U\) gives a violating cut by (1), since \(|S|\ge1\).

\sect{3}{Path labels and endpoint contacts}
Put \(h=1428s\). There are 100 groups indexed cyclically by \(g\in\mathbb Z/100\mathbb Z\). Neighbors in this cycle are called neighboring groups. All labels, blocks and sets described within a group are local to it. Each group has \(4h\) common labels and 100 blocks indexed by \(1\le i,j\le10\). A block has \(2h\) labels in positions \(p\in\mathbb Z/(2h)\). Thus each group has \(204h\) labels. Make one ordinary path per label and two additional special paths, each a single edge.

Partition \(T=X\sqcup Y\). The set \(Y\) is the disjoint union of sets \(Y_g\). Within \(Y_g\) make the following disjoint sets.
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Each of ten sets \(A_i\) has one ordinary member for each common label, one selector for each common label, and one selector for each residue modulo \(h\). Thus \(|A_i|=9h\).
\item Each of twenty sets \(B_{j,v}\), \(1\le j\le10\), \(v\in\{0,1\}\), has one member at each position modulo \(2h\). Biject the positions of version 0 to the first \(2h\) common labels, and those of version 1 to the other \(2h\). Use the same assignments for all \(j\).
\end{itemize}
Hence \(|Y_g|=130h\).

For \(X\), choose between \(h/2\) and \(h-1\) distinct starts in each block, including all multiples of four. Choose \(7400h+2\) starts in total. This lies between \(5000h\) and \(10000(h-1)\), and every intermediate total is possible by adding starts one at a time. Make a vertex \(x\) per start, in its group. Its set \(D(x)\) consists of that group's \(4h\) common labels and the window of \(h\) consecutive labels from its start in its own block, including the start. Now
\[
 |T|=7400h+2+100\cdot130h=20400h+2,
\]
the number of paths.

On an ordinary path with label \(C\), divide the vertices \(x\) with \(C\in D(x)\) as evenly as possible between its endpoints, giving each such \(x\) a contact to exactly its assigned endpoint. A block label belongs to at least \(h/4\) windows since its \(h\) possible starts include \(h/4\) multiples of four. A common label belongs to at least \(50h\) sets \(D(x)\). Thus even the smaller share is at least \(s\). On each special path divide \(Y\) evenly between its two endpoints, one contact per \(y\). There are no other endpoint contacts. Only \(Y\) will meet interiors.

\lead{Window bound}For \(Z\subseteq X\) put \(D(Z)=\bigcup_{x\in Z}D(x)\). In any group containing \(k>0\) members of \(Z\) we have at least
\[
 k+5h-1 \tag{3}
\]
labels in \(D(Z)\). Indeed, \(r\ge1\) chosen starts in a single block cover at least \(r+h-1\) positions. If a position is missed, break the cycle there and order the starts on the line. Each after the first adds at least one position. If none is missed, use \(r\le h-1\). Sum over occupied blocks and include the \(4h\) common labels.

\sect{4}{Which pairs of clique vertices occur together?}
A pair of distinct members of \(Y\) \emph{occurs} on a label when its members contact consecutive internal positions of that path, in either order. Consecutive internal positions will have disjoint neighborhoods in \(T\). We prescribe the union of the following occurrences, and no others.

\lead{Unrestricted pairs}Pairs from distinct nonneighboring groups occur on every label. Within a group, the same holds for pairs from different \(A\) sets or from different \(B\) sets, counting different versions as different sets.

\lead{Local labels}Within one \(A_i\) a pair occurs on the common labels of its ordinary members. Within one \(B_{j,v}\) it occurs on both assigned common labels. A member of \(A_i\) paired with the member at \(p\) in \(B_{j,v}\) occurs on position \(p\) of block \(i,j\) in the same group.

\lead{Extra labels for repeated choices}Use \(6h\) indices per group, one for each of the \(5h\) selector types and one repetition index per residue modulo \(h\). An index triggered in group \(g\) adds an occurrence on one label in each of the eight groups
\[
 P(g)=\{g+2,g+4,\ldots,g+16\}.
\]
For each source and each target assign the \(6h\) indices injectively to labels, with the same relative assignment everywhere. We call these extra occurrences penalties.
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Two selectors in the same \(A_i\) trigger both their indices. A common selector paired with its matching ordinary member in that \(A_i\) triggers the selector's index.
\item A residue selector paired with any \(B\) member of that residue in the group triggers the selector's index.
\item The two positions of the same residue in one \(B_{j,v}\) trigger that repetition index.
\end{itemize}

\lead{Neighboring groups}Each pair across \(Y_g,Y_{g+1}\) must occur at exactly one pair of consecutive positions in the entire host, on a path whose group lies outside
\[
 \{g,g+1\}\cup P(g)\cup P(g+1). \tag{4}
\]

\sect{5}{Realizing the occurrences}
Give each ordinary path \(2L\) internal positions, grouped in \(L=59150\) consecutive slots of two positions each. A rectangle consists of two disjoint subsets of \(Y\). Install its two sides as the contact sets of the two positions of a slot to realize all cross pairs. At first, use only odd slots and at most one rectangle per slot.

\lead{Prescribed rectangles}For each label the following list realizes all rules except the one for neighboring groups.
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Use one rectangle per unordered pair of distinct nonneighboring groups, hence \(4850\). Within groups use \(100\bigl(\binom{10}2+\binom{20}2\bigr)=23500\) for different \(A\) sets and different \(B\) sets.
\item For a common label use a star from its ordinary member to the rest of its \(A_i\) in each of ten sets, and from its assigned position to the rest of its \(B_{j,v}\) for each \(j\) in the corresponding version. A star is a rectangle with a singleton side. For a block label use just one rectangle from \(A_i\) to the two versions of position \(p\) in \(B_j\).
\item Each of the eight possible penalty sources contributes at most one index to this label. For a selector index install ten stars, one from each copy of the selector to all other selectors in its own \(A_i\) and to its specified matching partners. For a repetition index use one pair in each of the twenty \(B\) sets.
\end{itemize}
At most \(4850+23500+20+160=28530\) rectangles are needed, fewer than the \(29575\) odd slots. Each uses at most two groups.

\lead{Filling the slots}In every slot, even one without a rectangle, choose starts \(a,b\) of two neighboring pairs of groups \((a,a+1),(b,b+1)\). For each start \(u\) the path group must avoid (4) with \(g=u\). The two pairs must have cyclic distance at least two from each other, meaning that every cross distance is at least two. Require this distance also from every prescribed group of the slot and every group in an already filled adjacent slot.

Fill the slots bearing rectangles first. They are nonconsecutive. Then fill all remaining slots. A completed slot uses at most six groups, so the two neighbors together use at most twelve. A slot in the second stage has no prescribed groups of its own. The path restriction excludes at most 18 starts. Each group to avoid excludes at most four starts, and the second choice must also avoid the first pair. Even for that choice, at most \(18+4(12+2)=74\) starts are excluded. Make the rectangle placements and start choices for the paths of group zero and translate them cyclically for all other groups. This prescription depends only on the relative labels and \(Y\), independently of the starts used for \(X\).

Partition each \(Y_u\) into \(M=185640\) parts of size \(s\), since \(130h=Ms\). At each slot add the following contacts.
\[
\begin{array}{lll}
\toprule
 &\text{One whole part from}&\text{One vertex from}\\
\midrule
\text{First position}& Y_a & Y_{b+1}\\
\text{Second position}&Y_b &Y_{a+1}\\
\bottomrule
\end{array}
\]
Each start \(u\) therefore calls for a part of \(Y_u\) and an opposite vertex of \(Y_{u+1}\). By rotation all starts have the same total multiplicity, namely
\[
 2\cdot204hL=130hM .
\]
This is exactly the number of choices of a part and an opposite vertex. Assign these choices bijectively for each \(u\).

Across a slot boundary all pairs come from distinct nonneighboring groups. This follows from the distance rule and the separation of prescribed rectangles. Within a slot, besides the rectangle itself, the only cross pairs outside that unrestricted class are those joining the part to its designated opposite vertex. These realize each neighboring-group pair exactly once. Consecutive internal contact sets are disjoint. Thus the rules of Section 4 hold exactly, and every internal position has at least \(s\) contacts. Each \(y\in Y_u\) appears as a member of a part \(130h\) times, once for every member of \(Y_{u+1}\).

\sect{6}{Verifying the cuts}
Fix \(\varnothing\ne U\subsetneq T\) and write \(Z=U\cap X\), \(W=U\cap Y\). The active ordinary labels are precisely \(D(Z)\) and the union of the occurrences of pairs in \(W\). Indeed, endpoints already activate a path, and on the interior no single vertex hits consecutive positions. If \(W\) is empty, (3) suffices for (2). Otherwise both special paths activate, so we need at least
\[
 |Z|+|W|-1 \tag{5}
\]
ordinary labels. If all ordinary labels activate, (5) follows from \(U\ne T\).

Suppose some ordinary label is inactive. By the unrestricted pairs, \(W\) meets either one group or two neighboring groups, as the cycle has no triangle. Within each such group it uses at most one \(A\) set and at most one \(B\) set. In the group in question let \(o,z,b\) count ordinary \(A\) members, selectors and \(B\) members of \(W\), respectively. Write \(w=o+z+b\), and let \(f\) count the distinct penalty indices triggered there by pairs of \(W\).

\lead{Two local estimates}We have
\[
 w\le 11h,\qquad w\le 5h+f. \tag{6}
\]
The first inequality counts the two available sets. For the second, each repeated \(B\) residue triggers a distinct repetition penalty. After discounting these repetitions, at most \(h\) residues and \(4h\) ordinary members remain, besides selectors. When \(z\ge2\), every selector triggers its own index. A lone selector that escapes a penalty requires either a missing ordinary member or a missing residue. This proves (6).

At least \(w-1-f\) labels of this group itself activate from its \(W\) pairs. Indeed, if both sets are used, the cross pairs supply \(b\) distinct block labels. With two or more \(A\) members all \(o\) ordinary labels occur, and \(z\le1+f\). With one \(A\) member the \(b\) labels suffice. The same ordinary-label count works for \(A\) alone, with the singleton case immediate. With only \(B\), two or more members supply \(b\) distinct assigned labels, and a singleton requires none.

\lead{Combining the groups}If \(Z\) meets at least five groups, (3) gives at least \(|Z|+5(5h-1)\ge |Z|+22h\) labels, enough by (6). Otherwise for each group \(g\) of \(W\) choose one target in \(P(g)\) untouched by \(Z\). The target lists for two neighboring groups are disjoint and avoid both source groups.

In a group of \(W\) containing \(k\) members of \(Z\), count at least \(k+w-1-f\) labels of the group itself. For \(k=0\) this is the second local estimate. For \(k>0\) use (3) and (6). Count a further \(f\) labels in the chosen target, with no overlap. Each group of \(Z\) outside the groups of \(W\) contributes its own \(k\) plus at least \(5h-1\) extra.

This yields (5) unless \(W\) meets two groups and \(Z\) has no outside group. Then the count can be short by one. A pair across the two groups of \(W\) supplies a label outside both groups and both target lists by (4). Thus (5) holds in all cases and \(\tau(F)=1\).

\sect{7}{Edges that must survive}
An edge is forced if deleting it from \(F\) destroys \(1\)-toughness. A violating cut remains a violating cut after further edge deletions, so every spanning \(1\)-tough subgraph retains each forced edge.

Every path edge is forced by the cut \(T\), which would otherwise leave \(|T|+1\) components. For a special endpoint contact to \(y\), use \(U=\{y\}\). After its deletion only the other special path activates. For an interior contact contributed by a part, take its member \(y\) and the designated opposite vertex as \(U\). Their unique consecutive occurrence is destroyed, and neither can meet consecutive positions alone. Only the two special paths activate. Both tests give \(a(U)=|U|\) after deletion, as required by (1).

\lead{Ordinary endpoints}Fix a vertex \(x\) with window \(I\) in block \(i,j\) and consider its contact on a label \(C\in D(x)\). We construct a set \(W\subset Y_g\) of size \(5h\) whose pairs occur on exactly \(D(x)\setminus\{C\}\).
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item If \(C\) is a block label, take all \(4h\) ordinary members of \(A_i\), its selector for the residue of \(C\), and the positions of \(I\) except \(C\) in one \(B_{j,v}\).
\item If \(C\) is common, take all ordinary members of \(A_i\) except the one for \(C\), its common selector for \(C\), and the whole window in the version of \(B_{j,v}\) whose assigned half avoids \(C\).
\end{itemize}
In both cases the only selector has no matching partner. The window uses distinct residues, so there is no repetition penalty either. The \(A\) pairs supply precisely the desired common labels. The \(B\) pairs add no others, and the cross pairs supply exactly the selected block labels. Take \(U=W\cup\{x\}\). After deletion \(x\) has no contact on \(C\). Exactly \(5h-1\) ordinary paths and two special paths activate, giving \(a(U)=5h+1=|U|\). All these test sets are nonempty and proper. This forces every ordinary endpoint contact.

\lead{Minimization}Choose a spanning \(1\)-tough subgraph \(G\) of \(F\) with the fewest edges. All paths remain intact, so deleting \(T\) still gives exactly \(|T|\) components. Thus \(\tau(G)=1\). Minimality gives \(\tau(G-e)<1\) for every remaining edge, including any surviving clique or other contact edge.

\sect{8}{Degree bounds}
The forced contacts give at least \(s\) neighbors at each path endpoint and internal position, \(5h\) at each \(x\), and \(130h\) at each \(y\). Hence \(\delta(G)\ge s\).

For the upper bound work in \(F\). A path vertex has degree at most \(|T|+2\), and a vertex of \(X\) has degree at most \(|T|-1+5h\). On any ordinary path a fixed \(y\) belongs to at most 97 rectangles for nonneighboring groups, 19 for incompatible sets in its own group, one for the local common or block label and ten for penalties. Indeed, only its own group can supply a penalty involving it, with at most one index for the label. A \(B\) member can appear in all ten stars for a residue selector, whereas the twenty pairs for a repetition index are disjoint.

Using 130 as an upper bound for prescribed contacts per ordinary path, add the \(130h\) appearances in parts, \(M\) appearances as an opposite vertex, two special contacts and \(|T|-1\) clique neighbors. Since \(M\le130h\), this gives
\[
 d_F(y)\le (131\cdot20400+260)h+3<4\cdot10^9s .
\]
The other bounds are smaller. This proves the theorem. \fin

\par\addvspace{8pt}
\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical arguments, internal checks and manuscript. The proofs have not been independently verified by a human.
\par\addvspace{4pt}\lead{References}

\raggedright \refitem{1}L. Luo and B. Wu. \href{https://arxiv.org/abs/2612.38255v1}{Minimally 1-tough graphs of minimum degree three}. arXiv:2612.38255v1, 2026.
\refitem{2}H. Ma and W. Yang. \href{https://arxiv.org/abs/2612.48075v1}{Minimum degree and connectivity of minimally 1-tough graphs}. arXiv:2612.48075v1, 2026. See Lemma 2 and the question on p.~9.
\refitem{3}A. J. D. Russell. \href{https://doi.org/10.5281/zenodo.25808361}{Unbounded Minimum Degree in Minimally 4-Tough Graphs}. Version 1.0.0, Zenodo, 2026.
\par\endgroup
\end{document}